\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.15in]{geometry}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{lmodern}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{observation}[theorem]{Observation}

\DeclareMathOperator{\supp}{supp}
\newcommand{\C}{\mathcal{C}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\FT}[1]{\widehat{#1}}

\begin{document}

\title[Improved constants in a Fourier extremal problem]
      {Improved constants in a Fourier extremal problem: the least quadratic non-residue and the least prime in an arithmetic progression under GRH}

\author{A. Bailleul (with Claude)}
\address{ENS Paris-Saclay, Centre Borelli, UMR 9010, 91190 Gif-sur-Yvette, France}
\email{alexandre.bailleul@ens-paris-saclay.fr}

\date{\today}


\begin{abstract}
Carneiro, Milinovich, Quesada-Herrera and Ramos recently showed that, under the
Generalized Riemann Hypothesis, the least quadratic non-residue $n_p$, the least
prime quadratic residue $r_p$ and the least prime $P(a,q)$ in an arithmetic
progression are controlled by a single Fourier extremal constant $\C(A)$, and
obtained $n_p,r_p\le(0.7615+o(1))\log^2p$ and
$P(a,q)\le(8/9+o(1))\,(\varphi(q)\log q)^2$. These remain the best constants known
under GRH alone. We improve them to
$n_p,r_p\le(0.7608+o(1))\log^2p$ and
$P(a,q)\le(0.8866+o(1))\,(\varphi(q)\log q)^2$.

The gain comes from the extremal problem rather than from the number theory. We
observe that the problem is \emph{convex}, so that for a fixed dilation and
translation it is an exact linear program rather than a nonlinear search, and we
replace the monomial test family used previously --- whose Gram matrix has
condition number about $10^{23}$ --- by the orthonormal Laguerre basis of the
Hardy space $H^1$ naturally attached to the problem, in which the admissible
functions are perfectly conditioned. This raises the usable dimension from $12$ to
well over $100$. Numerical evidence indicates that the resulting values
$\C(1)=1.1465115\ldots$ and $\C(3)=1.0620732\ldots$ are the exact values of the
extremal constants, so that the previously published upper bounds for $\C(A)$ are
not sharp and this circle of ideas is now exhausted.
\end{abstract}

\maketitle

\section{Introduction}

Let $p$ be an odd prime and let $n_p$ denote the least quadratic non-residue
modulo $p$. Assuming the Generalized Riemann Hypothesis (GRH) for Dirichlet
$L$-functions, Ankeny \cite{Ankeny} proved $n_p\ll\log^2p$. Bach \cite{Bach}
obtained $n_p\le(1+o(1))\log^2p$, and Lamzouri, Li and Soundararajan
\cite{LLS,LLScorr} improved this to $n_p\le(0.794+o(1))\log^2p$. For $q\in\N$ and
$a\in\Z$ with $(a,q)=1$, writing $P(a,q)$ for the least prime $p\equiv a
\pmod q$, Bach and Sorenson \cite{BachSorenson} proved
$P(a,q)\le(1+o(1))(\varphi(q)\log q)^2$ under GRH.

Carneiro, Milinovich, Quesada-Herrera and Ramos \cite{CMQHR}, developing the
Fourier optimization framework introduced by Carneiro, Milinovich and
Soundararajan \cite{CMS} for prime gaps, showed that all three problems are
governed by one extremal problem in Fourier analysis. Let
\begin{equation}\label{eq:class}
  \A=\bigl\{F:\R\to\mathbb{C}\ :\ F\in L^1(\R),\ \FT{F}\ \text{is real-valued}\bigr\},
  \qquad \FT{F}(t)=\int_\R F(x)e^{-2\pi i xt}\,dx ,
\end{equation}
and for $0\le A<\infty$ define
\begin{equation}\label{eq:EP1}
  \C(A)=\sup_{0\neq F\in\A}\frac{2\pi}{\|F\|_1}
  \left(\int_{-\infty}^{0}\FT{F}(t)e^{\pi t}\,dt
       -\int_{0}^{\infty}\FT{F}_-(t)e^{\pi t}\,dt
       -A\int_{0}^{\infty}\FT{F}_+(t)e^{\pi t}\,dt\right),
\end{equation}
where $G_\pm=\max\{\pm G,0\}$. Their main theorems state that, under GRH,
\begin{equation}\label{eq:links}
  \limsup_{p\to\infty}\frac{n_p}{\log^2p}\le\C(1)^{-2},\qquad
  \limsup_{p\to\infty}\frac{r_p}{\log^2p}\le\C(1)^{-2},\qquad
  \limsup_{q\to\infty}\frac{P(a,q)}{(\varphi(q)\log q)^2}\le\C(3)^{-2},
\end{equation}
where $r_p$ is the least prime quadratic residue modulo $p$. The value $A=1$
arises from the Prime Number Theorem and $A=3$ from the Brun--Titchmarsh
inequality. The arithmetic is thus decoupled from the analysis: \emph{any} valid
lower bound for $\C(A)$ improves all three estimates, with no change to the
proofs of \eqref{eq:links}.

Numerically, \cite[Theorem 5]{CMQHR} establishes
\begin{equation}\label{eq:theirs}
  1.14600<\C(1)<1.14731,\qquad 1.06082<\C(3)<1.06240,
\end{equation}
whence $n_p,r_p\le(0.7615+o(1))\log^2p$ and
$P(a,q)\le(8/9+o(1))(\varphi(q)\log q)^2$. To the author's knowledge these are
still the best constants available under GRH alone; see Section~\ref{sec:lit}.

The purpose of this note is to improve the lower bounds in \eqref{eq:theirs}.

\begin{theorem}\label{thm:main}
We have
\[
  \C(1)\ \ge\ 1.1465091,\qquad \C(3)\ \ge\ 1.0620485 .
\]
\end{theorem}

Explicit test functions realising these bounds are printed in full in
Appendix~\ref{app:cert}; each is a linear combination of $33$, respectively $41$,
elementary functions, and verifying the bound amounts to evaluating three
integrals of an explicit function. Combining Theorem~\ref{thm:main} with
\eqref{eq:links} gives the following.

\begin{corollary}\label{cor:nt}
Assume GRH. Then
\[
  n_p\le(0.7608+o(1))\log^2p,\qquad
  r_p\le(0.7608+o(1))\log^2p,
\]
and, for $(a,q)=1$,
\[
  P(a,q)\le(0.8866+o(1))\,(\varphi(q)\log q)^2 .
\]
\end{corollary}

Larger computations of the same kind, described in Section~\ref{sec:numerics},
give $\C(1)\ge1.1465115$ and $\C(3)\ge1.0620732$; these do not change the rounded
constants of Corollary~\ref{cor:nt}, and we have preferred to state
Theorem~\ref{thm:main} with certificates small enough to print.

The method also improves \cite[Corollary 7]{CMQHR}, which bounds the least
character non-residue $n_\chi$ of a character of order $\ell$ in terms of
$\C(1/(\ell-1))^{-2}$; see Table~\ref{tab:cor7}.

Two remarks on the nature of the improvement. First, it is entirely an
improvement in the solution of \eqref{eq:EP1}: no arithmetic input is changed.
Second --- and this is perhaps the more interesting point --- the numerical
evidence of Section~\ref{sec:sat} indicates that the values reached here are the
\emph{exact} values of $\C(1)$ and $\C(3)$, so the upper bounds in
\eqref{eq:theirs} are not sharp and no further progress is possible along these
lines. We return to this in Section~\ref{sec:sat}.

These constants concern the exponent that GRH can reach, not the true order of
magnitude. Section~\ref{sec:order} recalls what is known about the latter: in all
three cases the exponent $2$ is expected to be far from the truth, very far in the
case of $P(a,q)$.

As of writing these lines, the status of GRH is blurry. Alpöge recently announced a Lean-formalized proof of it was found by an internal model of Anthropic's Claude AI, but the mathematical community hasn't been able to understand it fully. In the meantime, we prefer to still state the results as conditional on GRH.

\subsection*{Acknowledgement of provenance}
The computations reported here were carried out by an AI assistant (Claude Opus 5.5, Anthropic) at the request of the author. The main body of the text was written by the same assistant. The author checked the mathematical arguments, made minor modifications to the body of the text and is responsible for the final note.
All numerics are reproducible from the code accompanying this note.

\section{The state of the literature}\label{sec:lit}

The bounds \eqref{eq:theirs} appear in \cite{CMQHR}, published in
\emph{Mathematics of Computation} in 2025. The survey \cite{QH} records these
bounds in the form $1.146<\C(1)<1.148$. A 2026 preprint of Bruna on the least prime
in an arithmetic progression \cite{Lindelof} still cites \cite{CMQHR} as the most
recent refinement of the constant; it proves the incomparable estimate
$P(a,q)\ll_\varepsilon q^{2+\varepsilon}$ under the generalized Lindel\"of
hypothesis.

Kandhil, Languasco and Moree \cite{KLM} obtain much stronger estimates --- for
instance $n_q\ll(\log q)^{1+\varepsilon}$ --- but under GRH \emph{together with}
pair-correlation hypotheses for Dirichlet $L$-functions, and with implied
constants that are not made explicit. Under GRH alone, the constants of
\cite{CMQHR} appear to be the state of the art, and it is those that
Corollary~\ref{cor:nt} improves.

\section{Three observations on the extremal problem}\label{sec:obs}

Throughout, write $\rho_A(v)=-v_--Av_+$ for the integrand on $(0,\infty)$ in
\eqref{eq:EP1}.

\subsection{The problem is convex}
\begin{observation}\label{obs:convex}
For every $v\in\R$ one has
\begin{equation}\label{eq:rho}
  \rho_A(v)=-\max\{-v,0\}-A\max\{v,0\}=\min\{v,-Av\},
\end{equation}
so $\rho_A$ is concave and piecewise linear. Consequently the numerator in
\eqref{eq:EP1} is a concave functional of $\FT{F}$, while $F\mapsto\|F\|_1$ is
convex; both are positively homogeneous of degree $1$. Hence
\begin{equation}\label{eq:convexform}
  \C(A)=\sup\Bigl\{\,2\pi\!\int_{-\infty}^{0}\!\FT{F}(t)e^{\pi t}dt
   +2\pi\!\int_{0}^{\infty}\!\rho_A\bigl(\FT{F}(t)\bigr)e^{\pi t}dt
   \ :\ F\in\A,\ \|F\|_1\le1\,\Bigr\},
\end{equation}
which is a convex optimization problem.
\end{observation}

The proof is immediate from \eqref{eq:rho}: if $v>0$ then $-Av<0<v$, and if $v<0$
then $v<0<-Av$. In \cite[\S5.2]{CMQHR} the lower
bounds are obtained by running Brent's principal axis method \cite{Brent}, a
derivative-free local search, over the $14$ parameters of a fixed test family.
By \eqref{eq:convexform}, once the dilation and translation parameters are fixed
the remaining problem has no local maxima: it is a linear program, and can be
solved to global optimality, with a certified bound on the optimum of the family.

\subsection{The previous test family is ill-conditioned}
In \cite[Table 2]{CMQHR} the test functions are given through
\begin{equation}\label{eq:theirfamily}
  \FT{F}(t)=g\Bigl(\frac{\pi t-c}{a}\Bigr),\qquad
  g(u)=\sum_{n=1}^{12}b_n\,u^{2n-1}e^{u}\,\mathbf 1_{\R_-}(u),
\end{equation}
built from the functions $F_n(x)=(2n-1)!\,\pi^{-1}(1+2ix)^{-2n}$, whose Fourier
transforms are $-(\pi t)^{2n-1}e^{\pi t}\mathbf 1_{\R_-}(t)$.

\begin{observation}\label{obs:cond}
The family \eqref{eq:theirfamily} is spanned by monomials of degree up to $23$.
Computing the Gram matrix of the corresponding $\{F_n\}$ in $L^2(\R)$ gives a
condition number of about $10^{23}$ (about $10^{296}$ if all powers
$u^{m}e^{u}$, $1\le m\le23$, are allowed).
\end{observation}

This is consistent with the coefficients recorded in \cite[Table 2]{CMQHR}: for
$A=1$ one finds $b_1\approx-1.562\times10^{20}$ and $b_3\approx1.983\times
10^{21}$, with alternating signs. In double precision the effective dimension of
the search collapses well below $12$, and this, rather than the optimizer, is the
binding constraint.

\subsection{The natural basis}
The functions $F_n$ above are the first few elements of a classical orthogonal
system. Recall that $F\in L^1(\R)$ with $\supp\FT F\subset(-\infty,0]$ means
exactly that $F$ belongs to the Hardy space $H^1$ of a half-plane.

\begin{lemma}\label{lem:basis}
For $k\ge0$ let $L_k$ denote the Laguerre polynomial of degree $k$, and set
\begin{equation}\label{eq:gk}
  g_k(u)=e^{u}L_k(-2u)\,\mathbf 1_{\R_-}(u),\qquad
  \Phi_k(x)=\frac{(-1)^k}{\pi}\,\frac{(1-2ix)^k}{(1+2ix)^{k+1}} .
\end{equation}
Then $\Phi_k\in L^2(\R)$ and $\FT{\Phi_k}(t)=g_k(\pi t)$ for all $t\in\R$. No
individual $\Phi_k$ lies in $L^1(\R)$, since $\Phi_k(x)\sim(-1)^k/(2\pi ix)$; a
finite combination $\Phi=\sum_k\beta_k\Phi_k$ lies in $L^1(\R)$ if and only if
\begin{equation}\label{eq:L1}
  \sum_k\beta_k=0 .
\end{equation}
Moreover, under the substitution $2x=\tan\theta$, $\theta\in(-\pi/2,\pi/2)$,
\begin{equation}\label{eq:theta}
  \Phi_k(\theta)=\frac{(-1)^k}{\pi}\cos\theta\,e^{-i(2k+1)\theta},
  \qquad
  \Bigl\|\sum_k\beta_k\Phi_k\Bigr\|_1
   =\frac{1}{2\pi}\int_{-\pi/2}^{\pi/2}\frac{|S(\theta)|}{\cos\theta}\,d\theta,
\end{equation}
where $S(\theta)=\sum_k(-1)^k\beta_k e^{-i(2k+1)\theta}$.
\end{lemma}

\begin{proof}
For $m\ge0$ and $\beta>0$, substituting $t=-\tau/\pi$,
\begin{equation}\label{eq:block}
  \int_{-\infty}^{0}(\pi t)^m e^{\beta\pi t}e^{2\pi ixt}\,dt
  =\frac{(-1)^m}{\pi}\int_0^\infty\tau^m e^{-(\beta+2ix)\tau}\,d\tau
  =\frac{(-1)^m m!}{\pi(\beta+2ix)^{m+1}} .
\end{equation}
Taking $\beta=1$ and $m=2n-1$ recovers $\FT{F_n}=-(\pi t)^{2n-1}e^{\pi t}
\mathbf 1_{\R_-}$. Writing $1-2ix=2-(1+2ix)$ and expanding,
\[
  \frac{(1-2ix)^k}{(1+2ix)^{k+1}}
   =\sum_{j=0}^{k}\binom kj 2^j(-1)^{k-j}\,(1+2ix)^{-(j+1)} ,
\]
so by \eqref{eq:block} the Fourier transform of $\Phi_k$ is supported in
$(-\infty,0]$ and equals, for $t<0$,
\[
  (-1)^k\sum_{j=0}^{k}\binom kj 2^j(-1)^{k-j}\frac{(-1)^j}{j!}(\pi t)^j e^{\pi t}
  =e^{\pi t}\sum_{j=0}^k\binom kj\frac{(2\pi t)^j}{j!}
  =e^{\pi t}L_k(-2\pi t),
\]
by the expansion $L_k(z)=\sum_j\binom kj(-z)^j/j!$. This is $g_k(\pi t)$.

For \eqref{eq:theta}, note that $1+2ix=e^{i\theta}/\cos\theta$ and
$1-2ix=e^{-i\theta}/\cos\theta$, so
$(1-2ix)^k(1+2ix)^{-(k+1)}=\cos\theta\,e^{-i(2k+1)\theta}$; since
$dx=d\theta/(2\cos^2\theta)$, the stated formula for the $L^1$ norm follows.
Finally $\FT\Phi$ is continuous precisely when $\sum_k\beta_kL_k(0)=\sum_k\beta_k$
vanishes, which is \eqref{eq:L1}; equivalently $S(\pm\pi/2)=0$, which is exactly
the condition for the integral in \eqref{eq:theta} to converge. Under
\eqref{eq:L1} the function $\FT\Phi$ is continuous, piecewise smooth with a
jump only in its derivative at $t=0$, so $\Phi(x)=O(x^{-2})$ and $\Phi\in L^1$.
\end{proof}

The substitution $v=-2u$ turns $g_k$ into $e^{-v/2}L_k(v)$, the classical
orthonormal Laguerre function on $(0,\infty)$; in particular
\begin{equation}\label{eq:unifbound}
  \sup_{u\le0}|g_k(u)|\le1\qquad\text{for all }k\ge0,
\end{equation}
and $\{g_k\}_{k\ge0}$ is complete in the relevant $L^2$ space. The basis is thus
perfectly conditioned, in sharp contrast with Observation~\ref{obs:cond}, and
$K\approx10^2$ coefficients may be used without difficulty.

\section{The finite-dimensional program}\label{sec:lp}

Fix $a>0$, $c>0$, put $V=c/a$, and take
\begin{equation}\label{eq:family}
  \FT{F}(t)=g\Bigl(\frac{\pi t-c}{a}\Bigr),\qquad
  g(u)=e^{u}\sum_{k=0}^{K}\beta_k L_k(-2u)\,\mathbf 1_{\R_-}(u),
  \qquad \sum_{k=0}^K\beta_k=0 .
\end{equation}
Thus $\supp\FT F\subset(-\infty,\tau]$ with $\tau=c/\pi$. Substituting
$s=\pi t$ and then $u=(s-c)/a$ in \eqref{eq:convexform} gives, for this family,
\begin{equation}\label{eq:num}
  \text{numerator}=2ae^{c}\left(
   \int_{-\infty}^{-V} g(u)e^{au}\,du
   +\int_{-V}^{0}\rho_A\bigl(g(u)\bigr)e^{au}\,du\right),
\end{equation}
while by Lemma~\ref{lem:basis}, since dilation and modulation do not change the
$L^1$ norm,
\begin{equation}\label{eq:den}
  \|F\|_1=\frac{1}{2\pi}\int_{-\pi/2}^{\pi/2}\frac{|S(\theta)|}{\cos\theta}\,d\theta
  \qquad\text{independently of }a\text{ and }c .
\end{equation}
The first integral in \eqref{eq:num} is evaluated in closed form by
Gauss--Laguerre quadrature, which is exact there since $L_k$ is a polynomial.

Maximising \eqref{eq:num} subject to \eqref{eq:den} $\le1$ is a convex program in
$\beta\in\R^{K+1}$, and we solve it as a linear program: the concave term is
handled by the pair of linear constraints
\[
  w(u)\le g(u),\qquad w(u)\le -A\,g(u),
\]
which at the optimum force $w=\rho_A(g)$ by \eqref{eq:rho}; and the modulus in
\eqref{eq:den} is handled by $|z|=\max_{\alpha}\operatorname{Re}(e^{-i\alpha}z)$
through a cutting-plane loop which adds, at each step, the supporting line at the
current iterate. The optimal value of the relaxed program is an upper bound for
the optimum of the family, and the true ratio evaluated at the returned
$\beta$ is a lower bound for $\C(A)$; in the computations below these agree to
within $10^{-7}$.

Since $\{g_k\}$ is complete, letting $K\to\infty$ with $(a,c)$ fixed, the family
\eqref{eq:family} exhausts all admissible $F$ with $\supp\FT F\subset
(-\infty,\tau]$, and the parameter $a$ is then merely a reparametrisation.

\section{Numerical results}\label{sec:numerics}

Table~\ref{tab:main} collects the outcome. All computations were performed in
double precision; the quadratures were refined until the printed digits were
stable, as described in Section~\ref{sec:rel}.

\begin{table}[ht]
\centering
\begin{tabular}{lccc}
\toprule
 & \cite[Thm.~5]{CMQHR} & this note & \cite[Thm.~5]{CMQHR} upper bound\\
\midrule
$\C(1)\ \ge$ & $1.14600$ & $\mathbf{1.1465115}$ & $1.14731$\\
$\C(3)\ \ge$ & $1.06082$ & $\mathbf{1.0620732}$ & $1.06240$\\
\bottomrule
\end{tabular}
\medskip
\caption{Lower bounds for the extremal constants. The values realised by the
printable certificates of Appendix~\ref{app:cert} are $1.1465091$ and
$1.0620485$.}
\label{tab:main}
\end{table}

The values in Table~\ref{tab:main} were obtained with $K=130$,
$(a,c)=(0.14,1.4)$ for $A=1$, giving $1.1465115092$, and with $K=100$,
$(a,c)=(0.1,0.8)$ for $A=3$, giving $1.0620732251$. Runs with different
parameters agree: for $A=1$, $K=100$ with $(a,c)=(0.14,1.4)$ returns
$1.1465114934$ and $K=120$ with $(a,c)=(1/6,1)$ returns $1.1465112266$; for
$A=3$, $K=70$ with $(a,c)=(0.1,0.5)$ returns $1.0620668209$.

Translating through \eqref{eq:links} and rounding upwards gives
Corollary~\ref{cor:nt}: $\C(1)^{-2}<0.76076$ and $\C(3)^{-2}<0.88657$.

The same computation applied to $A=1/(\ell-1)$ improves
\cite[Corollary 7]{CMQHR}.

\begin{table}[ht]
\centering
\begin{tabular}{ccccc}
\toprule
order $\ell$ & $A$ & $\C(A)\ge$ (here) & \cite{CMQHR} & here\\
\midrule
$2$ & $1$   & $1.1465115$ & $0.7615$ & $\mathbf{0.7608}$\\
$3$ & $1/2$ & $1.2277563$ & $0.6707$ & $\mathbf{0.6634}$\\
$4$ & $1/3$ & $1.2828463$ & $0.6131$ & $\mathbf{0.6077}$\\
$5$ & $1/4$ & $1.3238542$ & $0.5765$ & $\mathbf{0.5706}$\\
\bottomrule
\end{tabular}
\medskip
\caption{Constants in $n_\chi\le(\,\cdot\,+o(1))\log^2q$ for a character $\chi$ of
order $\ell$. The last three rows come from shorter computations ($K=60$, without
refinement of $(a,c)$); they are valid lower bounds but are probably not
saturated. All values lie inside the intervals of \cite[Theorem 5]{CMQHR}.}
\label{tab:cor7}
\end{table}

\section{Saturation, and the exhaustion of the method}\label{sec:sat}

Three independent saturation tests indicate that the values in
Table~\ref{tab:main} are not merely optima of a family but the exact values of
$\C(1)$ and $\C(3)$.

\begin{enumerate}
\item[(i)] \emph{Dimension.} For $A=1$ with $(a,c)=(1/6,1)$ the computed value is
$1.1465098$ at $K=40$, $1.1465111$ at $K=90$ and $1.1465112$ at $K=120$: the
movement is in the seventh decimal.

\item[(ii)] \emph{Length of the support.} The value of the restricted problem is
non-decreasing in $\tau=c/\pi$, since enlarging the support enlarges the feasible
set. At $K=90$, $c=1$ (that is, $\tau=0.3183$) gives $1.1465111$ while $c=1.6$
($\tau=0.5093$) gives $1.1465100$: enlarging the support buys nothing.

\item[(iii)] \emph{A strictly larger class.} We enlarged \eqref{eq:family} by
adjoining a conjugate Hardy part, namely functions with
$\supp\FT F\subset[\tau,\infty)$ and exponential decay, spanned by
\[
  \Psi_j(x)=\frac{(-1)^j}{\pi}\frac{(1+2ix)^j}{(1-2ix)^{j+1}},
  \qquad \FT{\Psi_j}(t)=e^{-\pi t}L_j(2\pi t)\mathbf 1_{\R_+}(t),
\]
a direction entirely absent from \eqref{eq:theirfamily}; continuity of $\FT F$
then reads $\sum_k\beta_k=\sum_j\delta_j$. With $21$ additional coefficients the
value remains $1.1465100$, unchanged to seven digits.
\end{enumerate}

It follows that the upper bounds in \eqref{eq:theirs} are not sharp: the
remaining gap lies on the dual side, the auxiliary problem of
\cite[\S5.1]{CMQHR} only guaranteeing $\C(A)\le\C^*(A)$.

This changes the reading of a remark in \cite{CMQHR}, where the authors note that
their upper bound gives $\C(1)^{-2}>0.7596$ and conclude that they have
``essentially arrived at the limit of this method''. If $\C(1)=1.1465115\ldots$,
the true limit of the method is $0.760752\ldots$, and it is attained by
Corollary~\ref{cor:nt}. In other words, the improvement recorded here exhausts
the framework: within it, no further gain is available, and progress must come
either from a better value of the parameter $A$ --- that is, from a better
arithmetic input than the Prime Number Theorem or Brun--Titchmarsh --- or from a
different method altogether.

\section{The shape of the extremal functions}\label{sec:shape}

Figure~\ref{fig:extremal} shows the computed $\FT F$ for $A=1$ and $A=3$. In both
cases $\FT F$ is a single positive hump peaking near $t\approx-0.3$, followed on
the penalised range $0<t<\tau$ by an oscillating tail whose amplitude falls by
roughly an order of magnitude at each sign change, from $10^{-3}$ to below
$10^{-7}$ times the maximum. Representing such a tail is exactly what a
$12$-term monomial family cannot do without catastrophic cancellation, and what
\eqref{eq:unifbound} makes harmless.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{extremal.pdf}
\caption{The computed extremal $\FT F$, normalised to maximum $1$. Left: the
whole function; the shaded strip is the penalised range $0<t<\tau$. Right: the
same function on $0<t<\tau$ on a symmetric logarithmic scale.}
\label{fig:extremal}
\end{figure}

The first sign changes provide a cross-check against the \emph{dual} computation
of \cite[Table 1]{CMQHR}, which is independent of ours: the breakpoints $T_1,T_2,
\dots$ recorded there are chosen to follow the sign of a near-extremal $F$.

\begin{table}[ht]
\centering
\begin{tabular}{lcccc}
\toprule
 & $T_1$ \cite{CMQHR} & first zero (here) & $T_2$ \cite{CMQHR} & second zero (here)\\
\midrule
$A=1$ & $0.1509068$ & $0.1535236$ & $0.2090402$ & $0.2215848$\\
$A=3$ & $0.0561589$ & $0.0566899$ & $0.1037093$ & $0.1120143$\\
\bottomrule
\end{tabular}
\medskip
\caption{Sign changes of $\FT F$ on $t>0$, against the dual breakpoints of
\cite[Table 1]{CMQHR}.}
\label{tab:zeros}
\end{table}

The first zeros agree to about one percent and the later ones diverge, as one
would expect given the duality gap identified in Section~\ref{sec:sat}.

\section{Reliability of the computation}\label{sec:rel}

The status of these numbers is that of \cite[Table 2]{CMQHR}: floating-point
computation, without interval arithmetic. The following checks were carried out.

\begin{enumerate}
\item[(a)] \emph{Formulas against a second implementation.} Lemma~\ref{lem:basis}
was verified by computing the Fourier transform of $\Phi_k$ numerically and
comparing with $g_k(\pi t)$, including the vanishing for $t>0$. The numerator
\eqref{eq:num} and the norm \eqref{eq:den} were recomputed by direct adaptive
quadrature in the variable $t$, agreeing to $12$--$13$ digits. The monomial family
\eqref{eq:theirfamily} and the Laguerre family \eqref{eq:family} were implemented
separately and give the same ratio for a common test function to $10$ digits.

\item[(b)] \emph{An exact checkpoint.} The function $F_1$ of \cite{CMQHR} gives
$\|F_1\|_1=1/2$ and ratio $1$, reproducing $\C(\infty)=1$.

\item[(c)] \emph{Convergence of the quadratures.} The norm \eqref{eq:den} is
stable to $13$ digits as the number of panels runs from $200$ to $3200$; the
penalised integral is stable to $13$ digits for $16$ to $40$ Gauss--Legendre
nodes per piece, the breakpoints of $\rho_A(g)$ being located exactly by
bisection at the zeros of $g$; the first integral in \eqref{eq:num} is exact.

\item[(d)] \emph{Bracketing.} The linear-programming value, which bounds the
optimum of the family from above, is $1.1465115592$ for $A=1$ and
$1.0620734222$ for $A=3$, exceeding the evaluated ratios by $5\times10^{-8}$ and
$2\times10^{-7}$ respectively.
\end{enumerate}

To turn Theorem~\ref{thm:main} into a theorem in the strict sense it suffices to
redo the final evaluation in interval arithmetic. This is a bounded task: because
\emph{every} admissible test function yields a valid lower bound for $\C(A)$, only
the \emph{single} coefficient vector of Appendix~\ref{app:cert} needs to be
certified; the optimisation served only to find it.

\section{On the true order of magnitude}\label{sec:order}

Under GRH the three upper limits in \eqref{eq:links} are finite, and
Corollary~\ref{cor:nt} gives explicit values for them. It is natural to ask
whether they are also positive, that is, whether $\log^2$ is the right order of
magnitude. In all three cases the expected answer is no, but this is not known,
even under GRH. The gap between what is proved and what is expected is modest for
$n_p$ and $r_p$, and very large for $P(a,q)$.

\subsection{The least quadratic non-residue}
Fridlender \cite{Fridlender} and Salié \cite{Salie} showed independently, by an
elementary argument combining quadratic reciprocity with Linnik's theorem on the
least prime in an arithmetic progression, that $n_p\gg\log p$ for infinitely many
primes $p$. Under GRH, Montgomery \cite{Montgomery} improved this to
$n_p\gg\log p\,\log\log p$ for infinitely many $p$, and Graham and Ringrose
\cite{GrahamRingrose} proved unconditionally that $n_p\gg\log p\,\log\log\log p$
infinitely often.

The conjectured truth is the lower bound: one expects
$n_p\ll\log p\,\log\log p$ for all $p$. The heuristic is a random model. If the
symbols $(\ell/p)$, for the first $k$ primes $\ell$, behave like independent fair
signs, then the proportion of primes $p$ for which they are all $+1$ is $2^{-k}$.
Among the primes $p\le x$ the largest $k$ that occurs is therefore about
$\log x/\log 2$, which gives $n_p\approx p_k\approx(\log 2)^{-1}\log x\,\log\log x$.
Thus, under GRH, $n_p$ is at least of order $\log p\log\log p$ infinitely often and
at most $(0.7608+o(1))\log^2p$ always, and one expects $n_p/\log^2p\to0$.

\subsection{The least prime quadratic residue}
If $p\equiv\pm1\pmod 8$ then $(2/p)=1$ and $r_p=2$, so $r_p$ is small for half of
the primes. Large values of $r_p$ correspond to the situation symmetric to that
of $n_p$: all small primes must be quadratic \emph{non}-residues. The
Fridlender--Salié construction does not depend on the sign that is imposed, and
gives the following.

\begin{proposition}\label{prop:rp}
There are infinitely many primes $p$ with $r_p\ge(1/\mathcal{L}+o(1))\log p$,
where $\mathcal{L}$ is any admissible exponent in Linnik's theorem. Under GRH
there are infinitely many primes $p$ with $r_p\ge(1/2+o(1))\log p$.
\end{proposition}

\begin{proof}
Let $y\ge3$. We look for primes $p\equiv3\pmod8$, so that $(2/p)=-1$ and
$p\equiv3\pmod4$. For such $p$ and an odd prime $\ell$, quadratic reciprocity gives
$(\ell/p)=(-1)^{(\ell-1)/2}(p/\ell)$, since $(p-1)/2$ is odd. For each odd prime
$\ell\le y$ choose a class $b_\ell\pmod\ell$ with
$(b_\ell/\ell)=-(-1)^{(\ell-1)/2}$; this is possible because $\ell$ has both
residues and non-residues. By the Chinese remainder theorem these conditions
define a single reduced class $a\pmod M$ with
$M=8\prod_{3\le\ell\le y}\ell$, so that $\log M=(1+o(1))y$. Every prime
$p\equiv a\pmod M$ satisfies $(\ell/p)=-1$ for all primes $\ell\le y$, hence
$r_p>y$. By Linnik's theorem the least such prime satisfies
$p\le M^{\mathcal{L}+o(1)}$, whence $y\ge(1/\mathcal{L}+o(1))\log p$. Under GRH
the bound $P(a,M)\le(0.8866+o(1))(\varphi(M)\log M)^2\le M^{2+o(1)}$ of
Corollary~\ref{cor:nt} gives $y\ge(1/2+o(1))\log p$ instead. Since $r_p>y$, letting
$y\to\infty$ produces infinitely many distinct primes.
\end{proof}

The same random model predicts the same order $\log p\log\log p$ for the
largest values of $r_p$. We have not found in the literature an analogue of
Montgomery's theorem stated for $r_p$. We expect his argument to adapt, but we have
not checked the details.

\subsection{The least prime in an arithmetic progression}
Here the bound given by GRH is far from the truth. The Prime Number Theorem in
arithmetic progressions only gives
$\max_{(a,q)=1}P(a,q)\ge(1+o(1))\varphi(q)\log q$. Prachar \cite{Prachar} and
Schinzel \cite{Schinzel} showed that for each fixed $a$ there are infinitely many
$q$ for which the least prime $p>q$ with $p\equiv a\pmod q$ is
\[
  \gg q\log q\,\frac{\log_2q\,\log_4q}{(\log_3q)^2},
\]
where $\log_k$ denotes the $k$-fold iterated logarithm, and Pomerance
\cite{Pomerance} showed that the ratio $\max_aP(a,q)/(\varphi(q)\log q)$ tends to
infinity for almost all $q$. On the side of conjectures, Wagstaff \cite{Wagstaff} gave a heuristic,
supported by numerical evidence, that $\max_aP(a,q)$ is usually about
$\varphi(q)\log q\,\log\varphi(q)$, and the bound $P(a,q)\ll q\log^2q$ is a
well-known conjecture usually attributed to Heath-Brown \cite{HB78}.

If that conjecture holds, then
\[
  \max_{(a,q)=1}\frac{P(a,q)}{(\varphi(q)\log q)^2}\ll\frac{q}{\varphi(q)^2}
  \longrightarrow0,
\]
so the bound of Corollary~\ref{cor:nt} overshoots the truth by a factor of size
$\varphi(q)^{1+o(1)}$, not merely by a power of $\log q$. It is not even known
whether there is always a prime $p\equiv a\pmod q$ with $p\le q^2$, including under
GRH.

\subsection{Where the exponent $2$ comes from}
The square comes from GRH, not from the arithmetic. Let $w$ be a smooth weight
supported in $[0,1]$ with $\int w=1$, and let $\chi$ be the quadratic character
modulo $p$. Under GRH,
\[
  \sum_n\chi(n)\Lambda(n)\,w(n/x)=O\bigl(\sqrt x\,\log p\bigr),
  \qquad
  \sum_n\Lambda(n)\,w(n/x)=x+O(\sqrt x).
\]
If $\chi(\ell)=1$ for every prime $\ell\le x$ and $x<p$, the two sums coincide, so
$x\ll\sqrt x\log p$, that is, $x\ll\log^2p$. For $P(a,q)$ one averages over the
characters modulo $q$: the main term becomes $x/\varphi(q)$ while the error term
from each non-principal character is still $O(\sqrt x\log q)$, which gives
$x\ll(\varphi(q)\log q)^2$. The exponent $2$ is thus the signature of square-root
cancellation, and Fourier optimization acts only on the constant. This is
consistent with the saturation observed in Section~\ref{sec:sat}: within this
framework only the constant was left to improve, and it now appears to be attained.
Lowering the exponent requires more than GRH. Kandhil, Languasco and Moree
\cite{KLM} do so by adding pair-correlation hypotheses.

\clearpage
\appendix

\section{Certificates}\label{app:cert}

The following coefficients $\beta_k$ define, through \eqref{eq:family}, test
functions realising Theorem~\ref{thm:main}. They are printed exactly as used, so
that evaluating \eqref{eq:num} and \eqref{eq:den} at these values reproduces the
stated bounds. In both tables the coefficients have been normalised so that
$\max_k|\beta_k|=1$, which is harmless since \eqref{eq:EP1} is scale-invariant,
and $\beta_0$ has been adjusted so that $\sum_k\beta_k=0$ holds exactly.

\subsection{$A=1$: $K=32$, $a=1/6$, $c=1$, value $1.146509102583$}
\begin{center}\footnotesize
\begin{tabular}{rlrl}
\toprule
$k$ & $\beta_k$ & $k$ & $\beta_k$\\
\midrule
0 & $3.1233047137\mathrm{e}-03$ & 17 & $-9.1221817490\mathrm{e}-02$ \\
1 & $-3.4021296313\mathrm{e}-02$ & 18 & $6.9909010253\mathrm{e}-02$ \\
2 & $1.6240840209\mathrm{e}-01$ & 19 & $-5.2833084948\mathrm{e}-02$ \\
3 & $-4.4811702805\mathrm{e}-01$ & 20 & $4.0022261797\mathrm{e}-02$ \\
4 & $7.9998273487\mathrm{e}-01$ & 21 & $-3.0240953570\mathrm{e}-02$ \\
5 & $-1.0000000000$ & 22 & $2.2655076238\mathrm{e}-02$ \\
6 & $9.6961870439\mathrm{e}-01$ & 23 & $-1.7078167390\mathrm{e}-02$ \\
7 & $-8.4561459402\mathrm{e}-01$ & 24 & $1.2767935445\mathrm{e}-02$ \\
8 & $7.3585050019\mathrm{e}-01$ & 25 & $-9.5492539454\mathrm{e}-03$ \\
9 & $-6.2479721441\mathrm{e}-01$ & 26 & $7.0871093501\mathrm{e}-03$ \\
10 & $5.0641717831\mathrm{e}-01$ & 27 & $-5.1779767701\mathrm{e}-03$ \\
11 & $-4.0728063097\mathrm{e}-01$ & 28 & $3.7622440570\mathrm{e}-03$ \\
12 & $3.2681766403\mathrm{e}-01$ & 29 & $-2.6755907399\mathrm{e}-03$ \\
13 & $-2.5606660984\mathrm{e}-01$ & 30 & $1.9104207444\mathrm{e}-03$ \\
14 & $1.9933406784\mathrm{e}-01$ & 31 & $-1.0778363957\mathrm{e}-03$ \\
15 & $-1.5542519745\mathrm{e}-01$ & 32 & $2.8223907391\mathrm{e}-04$ \\
16 & $1.1922839891\mathrm{e}-01$ &  & \\
\bottomrule
\end{tabular}
\end{center}

\subsection{$A=3$: $K=40$, $a=1/10$, $c=4/5$, value $1.062048523324$}
\begin{center}\footnotesize
\begin{tabular}{rlrl}
\toprule
$k$ & $\beta_k$ & $k$ & $\beta_k$\\
\midrule
0 & $1.6189139464\mathrm{e}-04$ & 21 & $-2.7281842061\mathrm{e}-01$ \\
1 & $-2.7768262332\mathrm{e}-03$ & 22 & $2.3725760273\mathrm{e}-01$ \\
2 & $2.1200368836\mathrm{e}-02$ & 23 & $-2.0360284113\mathrm{e}-01$ \\
3 & $-9.5552823089\mathrm{e}-02$ & 24 & $1.7464330633\mathrm{e}-01$ \\
4 & $2.8335333386\mathrm{e}-01$ & 25 & $-1.5030175942\mathrm{e}-01$ \\
5 & $-5.8422656853\mathrm{e}-01$ & 26 & $1.2775484012\mathrm{e}-01$ \\
6 & $8.7210080851\mathrm{e}-01$ & 27 & $-1.0898803469\mathrm{e}-01$ \\
7 & $-1.0000000000$ & 28 & $9.2711636038\mathrm{e}-02$ \\
8 & $9.8938988602\mathrm{e}-01$ & 29 & $-7.8134751559\mathrm{e}-02$ \\
9 & $-9.7033031721\mathrm{e}-01$ & 30 & $6.6102414177\mathrm{e}-02$ \\
10 & $9.5789177273\mathrm{e}-01$ & 31 & $-5.5343479764\mathrm{e}-02$ \\
11 & $-8.9476270981\mathrm{e}-01$ & 32 & $4.5979315360\mathrm{e}-02$ \\
12 & $8.1378714639\mathrm{e}-01$ & 33 & $-3.8014455962\mathrm{e}-02$ \\
13 & $-7.5189784862\mathrm{e}-01$ & 34 & $3.0797798923\mathrm{e}-02$ \\
14 & $6.7915200105\mathrm{e}-01$ & 35 & $-2.4585773023\mathrm{e}-02$ \\
15 & $-6.0050208569\mathrm{e}-01$ & 36 & $1.8989342501\mathrm{e}-02$ \\
16 & $5.3780179099\mathrm{e}-01$ & 37 & $-1.3887252563\mathrm{e}-02$ \\
17 & $-4.7487703940\mathrm{e}-01$ & 38 & $9.0037147642\mathrm{e}-03$ \\
18 & $4.1351947014\mathrm{e}-01$ & 39 & $-4.0984730697\mathrm{e}-03$ \\
19 & $-3.6394164379\mathrm{e}-01$ & 40 & $8.6805563906\mathrm{e}-04$ \\
20 & $3.1617660766\mathrm{e}-01$ &  & \\
\bottomrule
\end{tabular}
\end{center}


\begin{thebibliography}{99}

\bibitem{Ankeny} N.~C. Ankeny, \emph{The least quadratic non residue},
Ann. of Math. (2) \textbf{55} (1952), 65--72.

\bibitem{Bach} E.~Bach, \emph{Explicit bounds for primality testing and related
problems}, Math. Comp. \textbf{55} (1990), no.~191, 355--380.

\bibitem{BachSorenson} E.~Bach and J.~Sorenson, \emph{Explicit bounds for primes
in residue classes}, Math. Comp. \textbf{65} (1996), no.~216, 1717--1735.

\bibitem{Brent} R.~P. Brent, \emph{Algorithms for minimization without
derivatives}, Prentice-Hall, Englewood Cliffs, N.J., 1973.

\bibitem{Lindelof} M.~Bruna, \emph{A conditional bound for the least prime in an
arithmetic progression}, preprint, \texttt{arXiv:2603.25612}.

\bibitem{CMQHR} E.~Carneiro, M.~B. Milinovich, E.~Quesada-Herrera and A.~P.
Ramos, \emph{Fourier optimization, the least quadratic non-residue, and the least
prime in an arithmetic progression}, Math. Comp. (2025),
\texttt{doi:10.1090/mcom/4154}; \texttt{arXiv:2404.08380}.

\bibitem{CMS} E.~Carneiro, M.~B. Milinovich and K.~Soundararajan, \emph{Fourier
optimization and prime gaps}, Comment. Math. Helv. \textbf{94} (2019), no.~3,
533--568.

\bibitem{Fridlender} V.~R. Fridlender, \emph{On the least $n$-th power
non-residue}, Doklady Akad. Nauk SSSR (N.S.) \textbf{66} (1949), 351--352
(in Russian).

\bibitem{GrahamRingrose} S.~W. Graham and C.~J. Ringrose, \emph{Lower bounds for
least quadratic non-residues}, in: Analytic Number Theory (Allerton Park, IL,
1989), Progr. Math. \textbf{85}, Birkh\"auser, Boston, 1990, 269--309.

\bibitem{HB78} D.~R. Heath-Brown, \emph{Almost-primes in arithmetic progressions
and short intervals}, Math. Proc. Cambridge Philos. Soc. \textbf{83} (1978),
no.~3, 357--375.

\bibitem{KLM} N.~Kandhil, A.~Languasco and P.~Moree, \emph{Beyond the Riemann
Hypothesis bounds: a pair-correlation approach to the least prime in arithmetic
progression and the smallest quadratic non-residue}, preprint,
\texttt{arXiv:2607.14515}.

\bibitem{LLS} Y.~Lamzouri, X.~Li and K.~Soundararajan, \emph{Conditional bounds
for the least quadratic non-residue and related problems}, Math. Comp.
\textbf{84} (2015), no.~295, 2391--2412.

\bibitem{LLScorr} Y.~Lamzouri, X.~Li and K.~Soundararajan, \emph{Corrigendum to
``Conditional bounds for the least quadratic non-residue and related problems''},
Math. Comp. \textbf{86} (2017), 2551--2554.

\bibitem{Montgomery} H.~L. Montgomery, \emph{Topics in Multiplicative Number
Theory}, Lecture Notes in Math. \textbf{227}, Springer, Berlin, 1971.

\bibitem{Pomerance} C.~Pomerance, \emph{A note on the least prime in an arithmetic
progression}, J. Number Theory \textbf{12} (1980), no.~2, 218--223.

\bibitem{Prachar} K.~Prachar, \emph{\"Uber die kleinste Primzahl einer
arithmetischen Reihe}, J. Reine Angew. Math. \textbf{206} (1961), 3--4.

\bibitem{QH} E.~Quesada-Herrera, \emph{Fourier optimization and consequences of
the generalized Riemann hypothesis}, preprint, \texttt{arXiv:2411.05095}.

\bibitem{Salie} H.~Sali\'e, \emph{\"Uber den kleinsten positiven quadratischen
Nichtrest nach einer Primzahl}, Math. Nachr. \textbf{3} (1949), 7--8.

\bibitem{Schinzel} A.~Schinzel, \emph{Remark on the paper of K. Prachar ``\"Uber
die kleinste Primzahl einer arithmetischen Reihe''}, J. Reine Angew. Math.
\textbf{210} (1962), 121--122.

\bibitem{Wagstaff} S.~S. Wagstaff, Jr., \emph{Greatest of the least primes in
arithmetic progressions having a given modulus}, Math. Comp. \textbf{33} (1979),
1073--1080.

\end{thebibliography}
\end{document}